\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor,booktabs}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Prime patterns in rational Lambert sums},
 pdfsubject={Signed coefficients and simultaneous patterns of selected divisors}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf1}

\newcommand{\calB}{\mathcal B}
\newcommand{\CC}{\mathbb C}
\newcommand{\M}{\mathcal M}
\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries Prime patterns in rational Lambert sums\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
Color the primes in any way with finitely many colors. To decide whether
an integer \(d\) belongs to a set \(A\), list the colors and multiplicities of
its prime factors in order of increasing prime and apply any fixed rule
to that list. We prove that every infinite set \(A\) chosen this way gives
an irrational sum \(\sum_{d\in A} 1/(b^d-1)\) for every integer \(b\ge2\).

Fix a positive integer \(a\) and ask \(m\) yes-or-no questions about
the same \(k\) primes \(a<p_1<\cdots<p_k\). Each question specifies
which primes to multiply together and asks whether \(a\) times their
product belongs to \(A\). With \(q\) colors, the colors of the \(k\)
primes determine all \(m\) answers, giving at most \(q^k\) answer patterns.

Now let \(A\) be any infinite set of positive integers. We prove that
if the Lambert sum \(\sum_{d\in A} 1/(b^d-1)\) is rational, then for
every sufficiently large \(k\) we can fix \(a\) and \(m\) questions,
each using the same number of primes, for which \emph{all \(2^m\) answer
patterns occur} as we vary the primes above any prescribed bound.
The number \(m\) of questions can grow faster than any fixed power of
\(k\). We obtain \(m\ge\exp(\theta(\log k)^{3/2})\) for any fixed
\(0<\theta<\sqrt{2/\log 2}\). We also prove rank bounds that survive
changes to many entries of a single membership table.

For each \(r\ge1\), let \(L_r\) be the sum of \(1/(b^d-1)\) over all
\(d\) with exactly \(r\) distinct prime factors, of arbitrary multiplicities.
By extending Hong's prime-factor theorem to bounded signed integer
coefficients, we prove that \(1,L_1,L_2,\ldots\) are linearly independent
over~\(\Q\).
\end{abstract}

\section{Choosing products of the same primes}

Suppose a rule for choosing integers is based entirely on the
multiplicities in their prime factorizations. It might choose every
product of an even number of distinct primes and then make arbitrary
decisions about every possible list of multiplicities containing a
repeat. If it chooses infinitely many integers, can the corresponding
terms \(1/(2^d-1)\) have a rational sum?

The answer is no. Take three large primes \(p<q<r\) and a fixed
multiplier \(a<p\).
The numbers \(apq,apr,aqr\) have the same prime multiplicities.
A rule of this kind gives three identical answers. Our test asks if
one can vary the primes to get every list of yes and no answers on a
fixed family of products. We prove that rationality would force this
freedom on families larger than any polynomial in the number of primes.
The family may involve larger subsets and need contain only
some of the subsets of that size.

Throughout let \(b\ge2\) be an integer, and write
\[
 S_b(f)=\sum_{d\ge1}\frac{f(d)}{b^d-1}=\sum_{n\ge1}b^{-n}F(n),
                   \qquad F(n)=\sum_{d\mid n} f(d).
\]
The equality follows by absolute convergence for bounded \(f\).
A selection \(A\) has \(f=\ind_A\). Write \(\omega,\Omega\) for the
numbers of prime factors counted without and with multiplicity,
respectively, and \(\tau\) for the divisor function. Logs without a
subscript are natural. Set
\[
        c_*=\sqrt{2/\log 2},\qquad
        B_\theta(k)=\lceil\exp(\theta(\log k)^{3/2})\rceil .
\]

\begin{theorem}\label{patterns}
Suppose \(A\) is infinite and \(S_b(\ind_A)\in\Q\).
Fix \(0<\theta<c_*\) and \(\epsilon>0\). For every sufficiently large
integer \(k\) there exist \(1\le a\le k^{2+\epsilon}\),
\(h+\Omega(a)\le k\), and a family \(\mathcal I\) of
\(B_\theta(k)\) different subsets of \(\{1,\ldots,h\}\), all of one
size, such that every word in \(\{0,1\}^{\mathcal I}\) occurs as
\[
              \left(\ind_A\left(a\prod_{i\in I}p_i\right)
                                          \right)_{I\in\mathcal I}
\]
for some primes \(Z<p_1<\cdots<p_h\), however large \(Z\) is.
\end{theorem}

The primes can depend on the word. The same tuple has to give all
its answers simultaneously. Taking the all-ones word shows that
\(\max_{\Omega(n)\le k}F(n)\ge B_\theta(k)\). But this count alone
would also be large for the rule choosing every integer.
Theorem~\ref{patterns} forces the availability of every mixture of
inclusions and omissions.

In fact, color the primes with any fixed number \(l\) of colors.
Decide membership of each integer by \emph{any} rule on the list of
colors and multiplicities of its distinct primes in increasing order.
Every infinite selection so obtained has irrational sum. Indeed take
\(Z>a\) in Theorem~\ref{patterns}. The colors of the \(h\) primes
determine the entire word, giving at most \(l^h\le l^k\) possibilities
when \(2^{B_\theta(k)}\) are required. With one color this answers
the opening question.

When each color occurs on infinitely many primes,
\cite[Theorem~1]{ordered} gives linear independence over \(\Q\),
together with \(1\), of the squarefree sums for distinct nonempty
color words. Here the rule for a single selection can use words of
unbounded length, allow repeated prime factors and use colors that
occur only finitely often.

\begin{theorem}\label{matrix}
Under the hypotheses of Theorem~\ref{patterns}, for all sufficiently large \(k\)
there are \(a\le k^{2+\epsilon}\) and \(r_1,r_2\ge0\) with the
following property. On primes above any bound there are coprime
squarefree \(D_1,D_2\), with \(\Omega(aD_1D_2)\le k\), such that
\[
        \big(\ind_A(ade)\big)_{
           d\mid D_1,\ \Omega(d)=r_1\ ;\ e\mid D_2,\ \Omega(e)=r_2}
\]
has complex rank greater than \(B_{\theta/2}(k)\) even after arbitrary
changes to at most \(B_\theta(k)\) entries.
\end{theorem}

This time the lower bound concerns one fixed table. A rank-one term
is a function of \(d\) times a function of \(e\).
Proposition~\ref{ranksprop} lets each term divide the primes differently
between its two factors, and even allows additional products of
functions of smaller groups of primes.

\subsection{Cancellation and the size of the support}

Erd\H{o}s asked whether every infinite selection gives an irrational
sum in base two \cite[p.~105]{erdos}. Hong \cite[Theorem~1]{hong}
proved that a rational example requires selected indices with a growing
number of distinct prime factors. He also located such indices between
two bounds, with control over their large prime factors.
Can a signed sum evade this restriction by cancellation? The answer
matters even for two disjoint selections. Knowing that their sums are
irrational leaves open whether their difference is rational.
Theorem~\ref{signed} retains Hong's conclusion for bounded integer
coefficients of either sign.

Here rational sums do exist, even with value zero. The M\"obius
function \(\mu\) gives \(F=\ind_{\{1\}}\), so \(S_b(\mu)=1/b\).
Consequently
\[
 S_b\big(b\mu-(b-1)\ind_{\{1\}}\big)
     =b\cdot\frac1b-(b-1)\cdot\frac1{b-1}=0.
\]
The coefficients in this example equal \(-b\) at every prime.

\begin{theorem}\label{signed}
Let \(f:\N\to\Z\) be bounded with infinite support and \(S_b(f)\in\Q\).
Fix \(\gamma>0\) and \(\tfrac12(\log 2)\gamma^2<\beta<1\).
As \(X\to\infty\), take any integer \(K\to\infty\) with
\(K\le\log\log X\), and set
\[
 s=\lfloor\gamma\sqrt{\log K}\rfloor,\qquad
 U=\exp(K^\beta),\qquad Z=X^{1/U}.
\]
For every sufficiently large \(X\) and any set \(\calB\) of at most
\(Z\) primes there is \(d\le3X\) with \(f(d)\ne0\) such that
\[
 s<\omega(d)\le\Omega(d)\le U,\qquad
 d=cu,\qquad c\le X^{1/U^2},\qquad u>1
\]
where \(u\) is squarefree with every prime factor above \(Z\) and
outside \(\calB\).
\end{theorem}

In particular, taking \(K=\lfloor\log\log X\rfloor\) and then
\(\gamma\uparrow c_*\) gives
\[
 \limsup_{\substack{d\to\infty\\f(d)\ne0}}
          \frac{\omega(d)}{\sqrt{\log\log\log d}}\ge c_* .
\]
Indeed \(d>Z\to\infty\) and \(d\le3X\). The theorem gives no
lower bound comparable to \(X\) for the position of the witness.

\begin{corollary}\label{layers}
Let the \(E_i\) be pairwise disjoint infinite sets of positive integers.
Suppose \(\omega\) is bounded on each \(E_i\), with a bound that may
depend on \(i\). Then \(1\) and the sums \(S_b(\ind_{E_i})\) are
linearly independent over \(\Q\). In particular, this holds for
\[
       L_r=\sum_{\omega(d)=r}\frac{1}{b^d-1},
       \qquad r=1,2,3,\ldots .
\]
\end{corollary}

\begin{proof}
Clearing denominators in a nontrivial relation would make \(S_b(f)\)
rational for \(f=\sum_{i\in I}c_i\ind_{E_i}\), where \(I\) is finite
and nonempty and every \(c_i\) is a nonzero integer.
By disjointness the support contains an entire infinite \(E_i\).
Yet \(\omega\) is bounded on the finite union involved, contradicting
Theorem~\ref{signed}.
\end{proof}

The exponents in \(L_1\) are the prime powers. Those in \(L_2\) are
the numbers \(p^u q^v\) with \(p<q\) prime and \(u,v\ge1\).
Distinct color words give disjoint sets of squarefree exponents,
so the corollary recovers the ordered-color conclusion whenever
each word occurs infinitely often. If only \(2\) is red and every
odd prime is blue, the word red--blue gives all \(2p\) with \(p\)
an odd prime, whereas red alone gives just \(2\).

More generally, if two selections have infinite symmetric difference
and their sums differ by a rational number, Theorem~\ref{signed}
applies to the difference of their indicators. The two sums themselves
cannot coincide. At the first differing index \(n\), the term outweighs
the entire subsequent tail \cite[Remark~4.1]{kovactao}, since
\[
   \sum_{j\ge1}\frac{1}{b^{n+j}-1}
   <\frac{1}{b^n-1}\sum_{j\ge1} b^{-j}
   \le \frac{1}{b^n-1}.
\]

\subsection{The argument}

Choose a positive integer \(Q\) with \(QS_b(f)\in\Z\). Each cut
\(m\ge0\) gives an integer
\begin{equation}\label{tail}
 C(m)=Q\sum_{j\ge1} b^{-j} F(m+j)
       =b^m QS_b(f)-Q\sum_{n\le m} b^{m-n}F(n).
\end{equation}
Call \(F(m+1),F(m+2),\ldots\) the row at \(m\). By \eqref{tail},
its first \(K\) entries determine the tail of \(C(m)\) after \(K\)
terms modulo one. If that tail lies in one of two disjoint
intervals inside \([0,1)\), we can tell which one from the first
\(K\) entries. This gives one bit per row. We arrange that every word
of \(N\) bits can be sent on \(N\) rows.

At each early depth many rows come from the same integer
by deleting one prime from each of several lists. They therefore
read the same table of selected divisors. Counting the possible tables
will prove Theorems~\ref{patterns} and~\ref{matrix}.

This uses Hong's construction of rows that coincide at early depths
and separate later \cite[Sections~3--4]{hong}. Tao and Ter\"av\"ainen
\cite[Sections~5.1--5.2]{tt} combine shifted and dilated tails for
the prime sum. The divisor removal and reflections of
\cite[Sections~2 and~4]{three} handle more factors. Hong iterates
the construction.
His proof needs many
coincidences. Here we also need an upper bound on the number of primes
involved in any one coincidence. We balance the number of reflections
of each early shift and use prime progressions to make each deletion
cost one prime. We can then count all the messages at once.

For signed \(f\), a large supply of nonzero coefficients need not give
a large count. We change several groups of primes together and take
a mixed difference. The key is to ensure that an unknown cofactor
left by the sieve cannot change this difference. This will let us
use Hong's determinant argument with no restriction on the denominator
or sign of \(S_b(f)\).

\section{The sieve and a supply of nonzero coefficients}\label{sieves}

\subsection{The estimates used below}

The use of congruences to control consecutive divisor counts goes back
to Erd\H{o}s \cite[pp.~63--65]{lambert}. For simultaneous progressions
we use Hong's quantitative sieve \cite[Lemma~3]{hong}, which builds
on the progression estimates of \cite[Lemmas~5--6]{variation}.
We record the precise input, including how to use unequal slopes.

Let the scale be \(P\), with \(1\le N\le(\log P)^{1/10}\) rows,
\(J=\lceil100\log\log P\rceil\) and
\(z_j=P^{\delta/(Nj^4)}\) for \(1\le j\le J\), where
\(\delta=1/200000\). Take an interval of at least \(P^{0.98}\)
consecutive values of an integer parameter \(v\).
At depth \(j\le J\) in each row exclude one class modulo each prime
in \((2Nj,z_j]\) when needed. For a prime lying between successive
cutoffs \(z_{l+1}<p\le z_l\), at most \(\min(Nl,p/2)\) classes are
excluded. This holds also below \(z_J\) with \(l\ge J\), using the
further bands of the cited lemma. Part (i) gives a surviving proportion
\(P^{-o(1)}\) and, on the uniform surviving sample, probability
\begin{equation}\label{res}
            \ll 2^{\omega(d)}/d+P^{-3/4}
\end{equation}
for any one residue modulo \(d\).

Consider positive affine forms \(y=y_i(j)\le3P\) through depth
\(\sqrt P\), of positive slopes \(W_i\) with the same prime support.
At depths \(j\le J\) exclude divisibility by primes in the indicated
range outside that support. Put \(g=(y,W_i)\), which is constant as
\(v\) varies. The bounds we use are
\begin{equation}\label{mean}
 \E\tau(y/g)\ll(\log P)^2,\qquad
 \E\tau(y/g)\ll N^4 j^{10}\tau(g)^2\quad(j\le J),
\end{equation}
with the last factor dropped when \((y/g,W_i)=1\) throughout.
For a common slope these are part (ii) of the cited lemma.
To see that the proof still applies, \(y/g\) is a primitive affine
form, so divisibility by \(d\) costs at most one class. Pair divisors
and apply \eqref{res} through \(\sqrt{3P}\), with total additive error
\(O(P^{-1/4})\). The unrestricted bound follows by
\(2^{\omega(d)}\le\tau(d)\). For the second bound, each permitted prime
costs \(1+2/(p-1)\le(1-1/p)^{-2}\). Those through \(2Nj\) together
cost at most \((2Nj)^2\) by including all integers in the last product.
Those above \(z_j\) through \(\sqrt{3P}\) cost \(O((Nj^4)^2)\)
by Mertens' product estimate \cite{mertens}. A prime of the slope still dividing the
quotient divides \(g\) and costs at most three, hence these cost at most
\(\tau(g)^2\). This argument uses the common residue bound separately
for each form.

\subsection{Finding a coefficient when signs can cancel}

\begin{lemma}\label{witness}
Under the hypotheses of Theorem~\ref{signed} there are fixed
\(R_*,t_0,\eta>0\) such that at every sufficiently large scale \(M\),
outside any list of at most \(M^{\eta/3}\) primes, there are at least
\(M^{\eta/4}\) pairwise disjoint nonempty sets \(V\) of at most \(t_0\)
primes above \(M^\eta\) satisfying
\[
       a\prod_{p\in V}p\le 3M,\qquad
       f\Big(a\prod_{p\in V}p\Big)\ne0
\]
with a common positive integer \(a\le R_*\).
\end{lemma}

\begin{proof}
For positive selections Hong \cite[Lemma~4]{hong} compares a shifted
tail with the initial one. To force a nonzero difference here, we
instead change one prime power, as in Ringer
\cite[Appendix~F.11.1]{ringer} and \cite[Section~3.2]{mass}.
See also Cook's prime-power differences \cite[Lemma~6.57]{cook}.
We put the two starts on a single progression so their other small
prime valuations agree with high probability.

Let \(B=\sup |f|\), and let \(L\) be a period of \(b^m S_b(f)\)
modulo one for all sufficiently large \(m\). If \(L\mid u\), then
\((C(m+u)-C(m))/Q\) is an integer for those \(m\).
Fix \(j_0\) such that \(Bb^{-j_0}<1/4\). We will choose a fixed
\(R>j_0\) large in terms of \(B,b,L,j_0\), before choosing the
following index \(d\).

Some support index has an exact prime power \(p^k>(4RL+1)^2\),
since bounded prime powers give only finitely many integers. Take
\(d\) least in the support with this exact valuation at \(p\). Then
\[
                         F(d)-F(d/p)=f(d)\ne0 .
\]
Indeed every other contributing divisor with valuation \(k\)
would be smaller. Take \(W\) the least common multiple of \(L\),
the product of primes through \(4R\), and all
\(\ell^{v_\ell(d)+1}\) for primes \(\ell\mid d\).
At each \(\ell\mid W,\ \ell\ne p\), impose
\[
 m+j_0\equiv\ell^{v_\ell(d)}\pmod{\ell^{v_\ell(W)}},\qquad
 u\equiv0\pmod{\ell^{v_\ell(W)+A}}
\]
for a fixed large \(A\) chosen below. For \(k\ge2\) impose
\(m+j_0\equiv p^{k-1},\ m+u+j_0\equiv p^k\bmod p^{k+1}\).
For \(k=1\) impose \(m\equiv0,\ m+u+j_0\equiv p\bmod p^2\).
These prescribe one class of \(m\bmod W\) and allow a fixed
positive \(u\) divisible by \(L\). Indeed \(p^{k-1}>4RL\)
when \(k\ge2\), and \(p>4RL\) otherwise. At \(j_0\) the parts
supported on \(W\) are exactly \(d/p,d\). At every other
\(1\le j\le R\) the \(p\)-valuations agree, both \(v_p(j-j_0)\)
when \(k\ge2\) and zero when \(k=1\).

Apply the sieve with \(P=M,N=2\) to \(m+j,m+u+j\) for
\(M<m\le3M/2\) in the stated class. All parameters except \(M\)
are fixed, so the length and size conditions hold eventually.
The tail bound must be independent of the size of \(d\).
For either form \(y\) at \(j>R\), put \(h=j-j_0\). Then
\[
                        (y,W)\mid Lh^3(h+1)j^2 .
\]
Away from \(p\), a prime occurring to exponent \(e\ge1\) in \(d\)
costs at most \(2v_\ell(h)\) in the gcd after removing extra powers
from \(L\). When \(v_\ell(h)<e\) it gives that valuation exactly,
and otherwise the cap \(e+1\le2e\) suffices. Primes outside \(d\)
cost the squarefree part of \(h+1\), apart from \(L\). At the switched
prime use \(k+1\le3(k-1)\) if \(k\ge2\), and the factor \(j^2\)
on the first row if \(k=1\). This proves the bound.

By \eqref{mean}, \(\E |F(y)|\ll_{B,L}(1+j)^{28}\) through \(J\)
for \(j>R\). Above \(J\) through \(\sqrt M\) we may pay
\(O_B(\tau(W)(\log M)^2)\) since \(W\) is now fixed, and thereafter
use \(O_B(M+j)\). Hence we can initially take \(R\) so large
that the expected sum of the two absolute weighted tails after \(R\)
is below \(b^{-j_0}/16\) for all sufficiently large \(M\).
With probability at least \(7/8\) their sum is below \(b^{-j_0}/2\).

For \(\ell\ne p\) dividing \(W\), the event
\(\ell^{v_\ell(W)+A}\mid m+j\) costs \(O(\ell^{-A}+M^{-3/4})\)
by \eqref{res}. Take \(A\) large after \(W\) so the union through
\(R\) costs less than \(1/8\). Only \(u\) needed those extra powers,
so the slope remains \(W\). Off this event all early \(W\)-parts
agree between the rows except at \(j_0\), and are bounded by
\(R_*=W^{A+1}\).

Put \(\eta=\delta/(2R^4)\). All outside primes at these depths exceed
\(M^\eta\), since \(W\) contains every prime through \(4R\).
By \eqref{res}, summing over squares through \(3M\) costs
\(O_R(M^{-\eta}+M^{-1/4})\). Hitting an excluded prime costs
\(O_R(M^{\eta/3}(M^{-\eta}+M^{-3/4}))\) in total, even with twice
the stipulated list length. Thus we can meet all the conditions.
If only divisors supported on \(W\) contributed, the early difference
of unscaled tails would be \(b^{-j_0}f(d)\). With the tail error it
has absolute value strictly between zero and one, a contradiction.

Some contributing divisor therefore uses a nonempty squarefree group
of outside primes, with at most \(t_0=\lceil 2/\eta\rceil\) members.
Repeat, excluding previously used outside primes, until there are
\(R_*\lceil M^{\eta/4}\rceil\) groups. This costs only
\(o(M^{\eta/3})\) additional exclusions. Pigeonholing the small part
gives the result.
\end{proof}

\section{Balancing the early coincidences}\label{formal}

A row will be a path of \(s\) choices. Each choice replaces a shift
\(h\) by \(dh-c\). Rows with the same terminal shift at an early depth
will read divisor sums at quotients of a common integer. At a late
depth, a congruence for one row must leave all other rows alone.

\subsection{How many reflections?}

The quadratic \(x^2-Dx\) takes equal values at \(x,D-x\).
Hong's choice \(D=2K+3-2j\) at depth \(j\) admits pairs of positive
integers exactly through \(j=K\). We want roughly \(R\) independent
choices of whether to reflect at \emph{every} early depth, where
\(R\asymp\log K\) is an integer. Hong \cite[Section~3]{hong} uses
intervals at powers of two to give a one-sided estimate. For control
on both sides we arrange that the reflection probabilities add up to
nearly the same number throughout the range.

Put \(P=\lceil\log K\rceil\). Start at the first odd integer \(c>P^2\).
At center \(c\) set \(l=2\lceil c/(2P)\rceil\) and use \(R\) copies of
\[
              I_c=[(c-l+1)/2,(c+l-1)/2]\cap\Z .
\]
Advance to \(c+l\) and include centers through the first above \(2K+1\).
At a uniform choice \(x\in I_c\) the probability of \(D-x\in I_c\)
is \(f_c(D)=(1-|D-c|/l)_+\). Widths are nondecreasing with consecutive
ratio \(1+O(1/P)\). Between consecutive centers the two functions
sum to \(1+O(1/P)\), by linearity and the endpoint values. At most
one further center to the right contributes, by \(O(1/P)\), and
earlier centers contribute zero. Below the first center the sum is
at most \(1+O(1/P)\). For each odd \(D\) from 3 up to but excluding
the first center add
\(\lfloor R(1-\sum_c f_c(D))_+\rfloor\) copies of
\(\{(D-1)/2,(D+1)/2\}\). These always reflect at that \(D\) and
never at another odd value.

There are \(O(P\log K)\) large centers by geometric growth and
\(O(P^2)\) small ones, giving \(J_0=O((\log K)^3)\) places. Every
choice lies in \([1,4K+2]\). For independent uniform choices the
mean number of reflections is \(R+O(R/P+1)\) at each early depth.
Discard strings for which, at any large center, the count in some
subinterval differs from its mean by more than \(10R^{3/4}\).
This costs a proportion \(O(P\log K\,R^{1/4}e^{-c_1\sqrt R})\) for
an absolute \(c_1>0\). Indeed test initial intervals at quantiles
spaced \(R^{-1/4}\) apart, using the attainable cut points on both
sides of each quantile. At each cut a binomial count deviates by
more than \(2R^{3/4}\) with probability \(O(e^{-c_1\sqrt R})\) by the
exponential moment bound. Monotonicity fills the intervals between
cuts, and subtracting initial counts gives the claim. At each \(D\)
the reflecting choices form an interval at each of boundedly many
active large centers. Thus every retained string has
\(R+O(R^{3/4}+R/P+1)\) available reflections at every early depth.

\subsection{Iterating the reflection}

First take just one choice \(x\) from \(\{1,2,3,4\}\) and put \(K=2\).
Consider the shift
\[
     h_x(j)=\alpha j+\Delta\big(x^2-(7-2j)x\big).
\]
At \(j=1\) the pairs \((1,4)\) and \((2,3)\) give equal shifts.
At \(j=2\) only \((1,2)\) remains, and at \(j=3\) all four shifts
are different. For instance, take \(\alpha=31,\ \Delta=5\). The
first pair gives \(h_1(j)=41j-30\) and \(h_4(j)=71j-60\).
Both shifts start at \(11\) when \(j=1\), then reach \(93\) and
\(153\) at \(j=3\). In Section~\ref{labels} we will see why this
lets two rows share information early and receive separate bits later.

Fix \(\lambda=\tfrac12(\log2)\gamma^2<1\) with \(\gamma>0\) and
\(s=\lfloor\gamma\sqrt{\log K}\rfloor\). Use Hong's formal variables
\(\alpha_l,\Delta_l\) for \(1\le l\le s\) and sets of monomials
\[
       \M_0=\{1\},\qquad
       \M_l=\alpha_l\M_{l-1}\ \cup\ \Delta_l\M_{l-1}\M_{l-1}.
\]
Expanding downwards from one factor, at width \(w\) choose \(u\)
of the factors to take the second branch. The exponents of the two
symbols are \(w-u,u\) and the next width is \(w+u\).
The degrees are therefore at most \(2^s-1\), and
\[
         |\M_l|\le\prod_{a=0}^{s-1}(2^a+1)\le K^{\lambda+o(1)}.
\]
In lexicographic order putting the latest \(\alpha\)'s first, before
all \(\Delta\)'s, the largest monomial in \(\M_{l-1}\) is
\(B=\prod_{i<l}\alpha_i\).

Start with \(h=j\). On entry to stage \(l\) write \(h=jB+v\) with
\(v\) on the \(d=|\M_{l-1}|-1\) other monomials. The lower terms
\(v\) shift the center of reflection. To keep the reflected choice
available, we give \(Bx\) a lower part \(q\) whose partner will be
\(-2v-q\). We trim the box of starting choices just enough to keep
the partner in the full box.

At early depths let \(A_0\) bound the coefficients of \(v\) in
absolute value, initially one. At each place choose \(x\) as in the
preceding subsection and an independent coefficient vector
\(q\in[-m,m]^d\cap\Z^d\) on those other monomials. Put
\[
 m=\lceil(d+1)A_0(\log K)^{10}\rceil,\quad
 W=\lceil10^5(K+2)^4(d+2)^4(m+2)^4\rceil,\quad z=Bx+q.
\]
Discard also strings with any \(q\) coordinate of magnitude above
\(m-2A_0\), at cost \(O(J_0dA_0/m)\) per stage. Thus \(-2v-q\)
is in the full box at every early input for a retained string.

For a string \(i\) with places \(u=0,\ldots,J_0-1\), put
\begin{align}
 U_i&=2\sum_u W^u z_u,&
 V_i&=\sum_u W^u\big((2K+3)Bz_u-z_u^2\big),\nonumber\\
 h'&=\alpha_l h+\Delta_l(hU_i-V_i).
                                                   \label{formalshift}
\end{align}
The coefficient of the new leading monomial is \(j\). Before the
weight \(W^u\), each place in \(hU_i-V_i\) has sum of absolute
coefficients below \(W/4\) at early depths, by the bounds
\(K+dA_0,4K+2+dm\) for \(h,z_u\). Use \((2W)^{J_0+2}\) for the
next \(A_0\). Its logarithm is
\(O(J_0)(\log K+\log(d+2)+\log(2A_0))\). Thus \(\log(2m)=K^{o(1)}\)
throughout since \(s\log(J_0+2)=o(\log K)\).
Write \(N_l^*,N_l\) for the full and retained numbers of strings
at stage \(l\) and \(N_*,N\) for their respective products.
Counting at most \((4K+2)(2m+1)^d\) choices per place and summing
the deleted fractions gives
\begin{equation}\label{rows}
             \log N_*\le K^{\lambda+o(1)},\qquad N/N_*\to1 .
\end{equation}

\subsection{Counting the coincidences}

Distinct incoming shifts give distinct outputs by the \(\alpha_l\)
coefficient. At a fixed early input, equality forces equality separately
at each place by the radix bound. The difference factors there as
\[
            (z-z')\big(2h-(2K+3)B+z+z'\big).
\]
Thus we can keep the choice or reflect it by
\((x,q)\mapsto(2K+3-2j-x,-2v-q)\). There is no fixed point by oddness.
For some \(b_K=o(R)\), the output of each retained string has between
\(2^{R-b_K}\) and \(2^{R+b_K}\) preimages in the full system.
A reflection may land on a discarded string, which is why we count
full preimages.

At \(j\ge K+1\) take the largest monomial \(g\) in any difference
\(z_u-z'_u\) and the last place where it occurs. In the factored
differences the coefficient of \(gB\) comes only from \(g\) times
\(B\), by multiplicativity of the order. The \(B\) coefficient in the
second factor lies between \(r=2(j-K-1)+1\) and \((8K+5)r\).
The coefficient of \(g\) in the first factor has magnitude at most
\(8K+4+2m\). Thus the last contributing place dominates the earlier
ones in the weighted sum. This proves late separation without bounding
\(v\). The same radix argument with just the first factor separates
the \(U_i\).

At a fixed early depth group the retained paths by terminal shift,
calling each group a fibre. Its predecessor shifts are unique at every
stage. The fibre is a product of its lists of retained preimages, one
list at each stage. Counting the corresponding disjoint sets of full
paths gives
\begin{equation}\label{fibres}
 \#\{\text{fibres at depth }j\}\le N_*2^{-s(R-b_K)},\qquad
               \text{each list has size at most }2^{R+b_K}.
\end{equation}
At one fixed early input the number of retained outputs at stage \(l\)
is at most \(N_l^*2^{-R+b_K}\).

\section{Turning the rows into integers}\label{labels}

Choose a last depth \(H>K\) and an initial modulus \(W_0>H\)
with a prescribed class \(n_0\bmod W_0\). At stage \(l\) choose
positive \(\alpha_l\equiv1,\ \Delta_l\equiv0\bmod W_{l-1}\).
Use pairwise coprime labels \(d_i>1\), coprime to \(\Delta_l\), and put
\begin{equation}\label{label}
 d_i=\alpha_l+\Delta_l U_i,\quad c_i=\Delta_l V_i,\quad
 h'=d_i h-c_i,\quad W_l=W_{l-1}\prod_{i\ {\rm retained}}d_i^2 .
\end{equation}
Quantities on the right from earlier stages are already evaluated.
Require every prime of \(d_i\) to exceed \(W_{l-1}\), the absolute
incoming shifts through \(H\), and the absolute values of
\begin{equation}\label{diff}
       U_i-U_{i'},\qquad (U_i-U_{i'})h-(V_i-V_{i'}).
\end{equation}
Preserve all formal distinctions through \(H\), including the
nonzero expressions in \eqref{diff}.

\paragraph{Avoiding accidental equalities.}
List the nonzero polynomials just specified and all unequal shift
differences at each stage for full paths. At each substitution view
each remaining polynomial in the future variables and keep one of
its nonzero coefficient polynomials in the present pair
\(\alpha_l,\Delta_l\). Each rules out at most its degree many values
of \(\Delta_l\) at which it becomes identically zero in \(\alpha_l\).
For any other step the number of excluded values of \(\alpha_l\)
is bounded by the sum of the degrees. Thus the substitutions preserve
all required distinctions regardless of coefficient heights.

\paragraph{Prime labels when size is unrestricted.}
For Theorems~\ref{patterns} and~\ref{matrix} each label must cost
just one prime. Take a multiple of \(W_{l-1}\) larger than all
forbidden positive steps. Primes congruent to one modulo this
fixed multiple have positive relative upper density by Williams
\cite[Theorem~1]{williams}. Indeed their reciprocal sum has a positive
multiple of \(\log\log x\) as main term, whereas relative density zero
would give \(o(\log\log x)\) by partial summation. After deleting any
finite initial segment, the Green--Tao theorem \cite[Theorem~1.2]{gt}
gives an arbitrarily long progression of these primes. Use its step
as \(\Delta_l\) and an interior prime as \(\alpha_l\). Allow more
than \(\max_i|U_i|\) places on either side and more interior choices
than forbidden roots. Then every label is a distinct prime in the
progression, as large as required. No such prime divides the step.

\paragraph{Reading the rows.}
Impose \(n_l\equiv c_i\bmod d_i^2\) for every retained label, keeping
the old class modulo \(W_{l-1}\). Backwards on a path,
\(n_{l-1}=(n_l-c_i)/d_i\) is in the old class.
Writing \(h_l\) for the shift, we have
\[
              y_l=n_l+h_l=d_i y_{l-1}.
\]
The label occurs exactly, meaning \((d_i,y_{l-1})=1\).
Indeed \(d_i\mid n_{l-1}\), and \(h_{l-1}\equiv j\bmod W_0\)
is nonzero through \(H\) and smaller in magnitude than its primes.
Modulo any prime of another label \(d_{i'}\), the value of \(y_l\)
equals \(\Delta_l\) times the second expression in \eqref{diff}.
It vanishes precisely for a coincident output, in which case \(d_{i'}\)
too occurs exactly by its own backward formula. Later labels preserve
all these valuations.

With terminal integer \(n=n_s\), path \(\nu\), starting integer
\(m_\nu\) and product \(D_\nu\) of its labels we have
\begin{equation}\label{read}
                 n+h_\nu(j)=D_\nu(m_\nu+j).
\end{equation}
At an early depth the left side contains exactly the labels of the
fibre lists among all stage labels. At \(K<j\le H\) it contains just
the path labels. All late shifts through \(H\) are distinct across
paths and depths and avoid the early ones.

Return to \(41j-30\) and \(71j-60\). Impose
\(n\equiv30\bmod 41^2\) and \(n\equiv60\bmod 71^2\).
The cuts are \(m_1=(n-30)/41\) and \(m_4=(n-60)/71\).
At depth one, \(n+11=41\cdot71\,w\) with \((w,41\cdot71)=1\).
Thus the two rows read
\[
        F(m_1+1)=F(71w),\qquad F(m_4+1)=F(41w).
\]
Both counts come from the same table of divisors of \(n+11\), each
omitting the divisors containing one of the two primes. At depth three
the integers are \(n+93\) and \(n+153\). A prime larger than \(71\)
can be imposed on either one without dividing the other.

\section{Prescribing a bit on every path}\label{message}

Assume \(f=\ind_A\) as in Theorem~\ref{patterns}. Use
\(R=\lceil\lambda\log_2 K\rceil\) in Section~\ref{formal}.
We will force one count at a distant depth to be large enough to
distinguish a bit from the rest of its tail, yet small enough to
remain visible modulo one. Both estimates must survive multiplication
of the intended argument by a cofactor from the sieve.

\subsection{Finding an interval of slow growth}

By Lemma~\ref{witness} one fixed \(a_0\) occurs with arbitrarily many
disjoint groups of arbitrarily large primes, each giving a selected
index after multiplication by \(a_0\). Consider
\[
  V(t)=\lim_{z\to\infty}\max\{F(a_0D):\Omega(D)\le t,\
                          p\mid D\Rightarrow p>z\}.
\]
The maximum stabilizes because it is integer valued, nonincreasing
in \(z\), and at most \(\tau(a_0)2^t\). Taking unions of the groups
shows \(V(t)\to\infty\). Put
\(P_0=\lceil100\log_2(NK)\rceil=o(K)\) by \eqref{rows}.
Choose \(t\) arbitrarily large with
\[
                 V(t)>b^{2K},\qquad V(t+P_0)\le b^{K/10}V(t).
\]
Otherwise iteration with step \(P_0\) would exceed the exponential
upper bound. Put
\[
 L=\lfloor\log_b V(t)\rfloor+\lfloor K/2\rfloor+O_{a_0}(1),
                  \qquad H=(t+N+K+2)^4 ,
\]
adjusting \(L\) so that \(L+1\equiv a_0\bmod a_0\operatorname{rad}(a_0)\).
Here \(\operatorname{rad}\) is the product of distinct prime factors.
We have \(K<L<H\).

Choose \(W_0\) with all primes through \(4NH+2a_0\), each to a
power exceeding \(2H+2a_0^2+10\). At primes dividing \(a_0\)
choose \(n_0\equiv1\) modulo that power. At each other prime take
one of \(1,2\) avoiding \(-L\) modulo the prime. Then
\((n_0+j,W_0)\mid(j+1)(j+2)\) at all depths. Through \(H\) the
part \(a_j\) supported on these primes is fixed exactly, and
\(a_L=a_0\). Use Section~\ref{labels} with prime labels beyond any
given cutoff \(Z\), increasing it above the initial modulus as needed.

\subsection{One progression for each message}

For each path \(\nu\) choose a product \(D'_\nu\) attaining \(V(t)\)
with \(\Omega(D'_\nu)\le t\). Take their prime supports pairwise
disjoint by successively increasing the cutoff. Require all these
primes to exceed \(W_s\), all absolute differences of terminal shifts
through \(H\), and the stabilization thresholds for \(V(t),V(t+P_0)\).
Repeated primes within a product are allowed.

Given a word of \(N\) bits retain the class modulo \(W_s\).
For each path marked one impose
\[
           n+h_\nu(L)\equiv p^e\bmod p^{e+1}
                          \qquad(p^e\parallel D'_\nu).
\]
For a zero bit impose nothing. Call the resulting modulus \(W'\).
The new primes in this modulus occur through \(H\) just at the intended
positions, to their exact powers. At a marked position
\(m_\nu+L=a_0D'_\nu w\), with \(w=y/(y,W')\) for
\(y=n+h_\nu(L)\). At every other late position through \(H\) we have
\(m_\nu+j=a_j w\) with the analogous quotient. All quotients are
coprime to \(W'\) through \(H\).

Now send the sampling scale \(X\) to infinity with everything else
fixed. Take \(X<n\le2X\) in this progression, using the sieve of
Section~\ref{sieves} at \(P=X\) with \(2N\) rows. In addition to the
original \(N\) shifts use \(N\) extra rows repeating \(h_\nu(L)\)
at every depth. This lets the distant count receive the much stronger
depth-one estimate. The shifts are affine in \(j\) on the original
rows. Hence all forms are in \([1,3X]\) through \(\sqrt X\) eventually,
the starts are positive, and the interval and row bounds hold.

Eventually \(J>H\). Every quotient through \(H\) has all primes
above \(z_H=X^{\delta/(2NH^4)}\) by the sieve and \(W_0\).
With probability tending to one they are squarefree, by summing
\eqref{res} for squares of primes between \(z_H\) and \(\sqrt{3X}\)
at these finitely many positions. At all early positions and at \(L\)
we can require \(\tau(w)\le(NK)^{30}\). Indeed \eqref{mean} at depths
through \(K\) and at synthetic depth one, followed by Markov's
inequality and a union bound, gives failure probability \(o(1)\)
as \(K\to\infty\) for sufficiently large \(X\).
On this event \(\Omega(w)\le P_0\) at these positions. Thus
\[
                     V(t)\le F(m_\nu+L)\le V(t+P_0)
\]
on marked rows, by positivity and the stabilized upper bound.

\subsection{The remaining terms}

Omit just the marked terms at \(L\). For \(K<j\le H\) the remaining
counts have expectations \(O(N^4(j+2)^{12})\) by \eqref{mean}
and the bound on \(a_j\). Their sum over all paths with weights
\(b^{-j}\) has mean \(b^{-K+o(K)}\) or smaller.
At any later position \(y=n+h_\nu(j)\), the gcd \(g=(y,W')\)
satisfies
\[
             \tau(g)\le (j+1)(j+2)\,3^{sN}2^{2Nt}.
\]
The small part obeys the same gcd bound as before, the labels use
squares of at most \(sN\) primes, and the extra moduli use at most
\(2Nt\) factors with multiplicity. Through \(J\) the resulting
expectation for \(\tau(y)\) is \(O(N^4 j^{10}\tau(g)^3)\).
The weighted total beyond \(H\) through \(J\) is at most
\(b^{-H+o(H)}\) by the choice of \(H\). Through \(\sqrt X\) beyond
\(J\), use the unrestricted bound in \eqref{mean} with the same gcd
estimate. The weighted total tends to zero for fixed earlier data
because \(J\ge100\log\log X\). Beyond \(\sqrt X\) use
\(F(m_\nu+j)\le3X+j\).

Consequently for each message there is a sample with all the preceding
good properties and with the sum of the remaining weighted terms after \(K\) over
all paths at most \(b^{-3K/4}\). In fact a positive proportion of the sifted
sample works by Markov's inequality. A marked term by itself lies in
\[
           [b^{-K/2-O_{a_0}(1)},\ b^{-2K/5+O_{a_0}(1)}].
\]
The two ranges of tails, after multiplication by \(Q\), are disjoint
inside \([0,1)\) for large \(K\). By \eqref{tail}, the early vector
\((F(m_\nu+j))_{\nu,\,1\le j\le K}\) determines the word.
It therefore takes at least \(2^N\) different values.

\section{Counting the tables}\label{ranks}

The two bounds in \eqref{fibres} serve different purposes. Counting
paths in the full boxes saves a factor of \(2^{s(R-b_K)}\) in the
number of tables we have to describe. We also need each list to be
short, since every prime in a list
occupies a position in the table. With \(R=\lceil\lambda\log_2 K\rceil\)
the lists have at most \(K^{\lambda+o(1)}\) entries each. We take \(k\)
slightly larger on this scale to leave room for the remaining primes.

Fix \(0<\theta<c_*\) and \(\epsilon>0\). We can choose
\(0<\lambda<\lambda'<1\) so close to one that
\[
 \frac2{\lambda'}<2+\epsilon,\qquad
 c_0:=\frac{\gamma\lambda}{(\lambda')^{3/2}}>\theta,\qquad
 \gamma=\sqrt{2\lambda/\log2}.
\]
Indeed \(c_0=c_*(\lambda/\lambda')^{3/2}\). For every large \(k\)
use \(K=\lfloor k^{1/\lambda'}\rfloor\). Write
\(L_k=(\log k)^{3/2}\). Then
\(sR\log2=(c_0+o(1))L_k\). In a sample for any word, an early
terminal integer at depth \(j\) has the form
\[
                  y=a_j D,\qquad a_j\le(K+1)(K+2),
\]
where \(D\) is squarefree on primes above \(Z\), coprime to \(a_j\).
It comprises all the prime labels of this fibre and the remaining
quotient \(w\). Consequently
\[
 \Omega(D)\le s\,2^{R+b_K}+P_0\le K^{\lambda+o(1)},\qquad
              \Omega(y)\le k,\qquad a_j\le k^{2+\epsilon}.
\]
For each path in the fibre the early count is \(F(y/D_\nu)\).
The crucial saving is that we describe the selection on divisors
of \(y\) just once for the whole fibre.

\subsection{Arbitrary membership patterns}

For each \(a\mid a_j\), write the primes of \(D\) in increasing order
\(p_1,\ldots,p_h\). The Boolean table
\begin{equation}\label{boolean}
                 I\longmapsto f\Big(a\prod_{i\in I}p_i\Big)
                          \qquad(I\subseteq[h])
\end{equation}
records the selected divisors with exact small part \(a\).
Record also \(h\) and the positions of the known labels in this order
using \(O(k\log(2k))\) bits. These data give all the readings in the
fibre, since a divisor contributes exactly when its subset avoids
the path's deleted primes.

Choose \(\rho\) strictly between \(\theta\) and \(c_0\). Suppose that
for every allowed \(a,h\) the number of tables \eqref{boolean} with
primes above \(Z\) were less than \(2^{\exp(\rho L_k)}\).
There are at most \(k^{2+\epsilon}\) small parts per fibre and
\eqref{fibres} bounds the number of fibres. The base-two logarithm of
the total number of possible early vectors would be at most
\[
     K N_* 2^{-s(R-b_K)}\,k^{O(1)}\exp(\rho L_k)=o(N),
\]
contradicting Section~\ref{message}.

Use the Sauer--Shelah bound \cite{sauer,shelah}. Suppose \(u\) is the
largest number of coordinates on which a family of binary words
of length \(n\) realizes every pattern. Its size is at most \(\sum_{i\le u}\binom ni\).
For clarity, take the two sections at the last coordinate. Their sizes
sum to those of their union and intersection. The union can realize
all patterns on at most \(u\) coordinates, and the intersection at
most \(u-1\), since both extensions occur. Induction proves the
bound, starting with at most one word for \(u=0\).
The sum is at most \((n+1)^u\) by padding sorted subsets.
With \(n=2^h\), some family realizes all patterns on at least
\(\exp(\rho L_k)/(h+1)\) coordinates. At least a fraction \(1/(h+1)\)
have one size, enough for Theorem~\ref{patterns}. For fixed \(k\)
only finitely many \(a,h,\mathcal I\) are possible. One choice recurs
for arbitrarily large cutoffs, proving the stated quantifiers.

\subsection{A single table resistant to changes}

Partition the prime positions of \eqref{boolean} into \(s\) nonempty
blocks. View the table as an array with one variable per block,
the subset \(I_i\) chosen from block \(i\). We allow two kinds of
terms, with arbitrary complex-valued functions as factors.
\begin{itemize}
\item A \emph{product term} is \(\prod_{i=1}^s g_i(I_i)\).
\item A \emph{balanced term} is \(g((I_i)_{i\in C})h((I_i)_{i\notin C})\),
where \(|C|=\lfloor s/2\rfloor\). Each term may use a different \(C\).
\end{itemize}
Fix a division of the blocks into halves \(U,V\) of sizes
\(\lfloor s/2\rfloor,\lceil s/2\rceil\). Write
\(w_U=\sum_{i\in U}|I_i|\) and \(w_V=\sum_{i\in V}|I_i|\).
At fixed totals \(w_U=r_1,\ w_V=r_2\) we have the matrix of
Theorem~\ref{matrix}. A balanced term with \(C=U\) has matrix rank
at most one. A term that splits the rows and columns differently
can have much higher rank. We will rule out even a sum that mixes
both kinds of terms.

\begin{proposition}\label{ranksprop}
Under the hypotheses of Theorem~\ref{patterns}, for every sufficiently
large \(k\) we can fix \(a\le k^{2+\epsilon}\), \(h+\Omega(a)\le k\),
a partition of the \(h\) positions into \(s\) blocks, halves \(U,V\)
and totals \(r_1,r_2\) as above. For every \(Z\) there are primes
\(Z<p_1<\cdots<p_h\) for which the following holds on the restriction
of \eqref{boolean} to \(w_U=r_1,\ w_V=r_2\).

Even after arbitrary complex changes to at most \(B_\theta(k)\) entries,
the restricted table is not an entrywise limit of sums of up to
\(B_\theta(k)\) product terms \emph{plus} up to \(B_{\theta/2}(k)\)
balanced terms. Each sum is evaluated only on the restricted table.
\end{proposition}

\begin{proof}
Choose \(\theta<\theta'<c_0\). We first prove the assertion for a
full table at the larger budgets given by \(\theta'\), without
restricting either total.

\paragraph{Projecting to the path readings.}
At one fibre let the \(s\) lists have lengths \(n_1,\ldots,n_s\),
and put \(m=\prod_l n_l\). Make each list a block and distribute
the other primes of \(D\) among them in any fixed way. For each
small part \(a\) sum the entries of \eqref{boolean} over subsets
avoiding the deleted prime in each block. This gives the contribution
of \(a\) to the \(m\) path readings. The operation is linear separately
on the array indices. In block \(l\) its matrix has entry
\(\ind_{\{p\notin I\}}\) in row \(p\) and column \(I\).
Thus product terms and balanced terms project to terms of the same
type on the much smaller lists. Changing one original entry adds
one scalar multiple of a known zero-one array once its location
is specified.

\paragraph{Counting the projected arrays.}
We need a count that does not bound the complex coefficients.
The closure of the image of a polynomial map
\(\CC^v\to\CC^m\) of degree at most \(d\) contains at most
\(\binom{v+dmH}{v}\) points of \(\{0,\ldots,H\}^m\).
Indeed for each such point take its indicator on the grid, a product
of univariate Lagrange polynomials of total degree at most \(mH\).
Their pullbacks are linearly independent, since an identity on the
image holds on the closure, where evaluation isolates each coefficient.
Counting monomials of degree at most \(dmH\) proves the claim.

Suppose every small-part table used for every message admits such
a mixed approximation after changes. Put \(P=B_{\theta'}(k)\) and
\(T=B_{\theta'/2}(k)\). Pad sums with zero terms. Only finitely
many lists of \(T\) divisions are possible at fixed \(k\), so we can
pass to a subsequence on which the list is fixed. Only the sum has
to converge. The divisions and the locations of the changes cost
\(O(sT+(k+1)P)\) bits.

Restoring the changed entries after projection takes at most \(P\)
scalar parameters. Each projected product term uses at most
\(\sum_l n_l\) parameters, and each factor in a projected balanced
term uses at most \(2^{\lceil s/2\rceil(R+b_K)}\) by \eqref{fibres}.
The contribution of \(a\) to the readings therefore lies in the closure of a
polynomial image of degree at most \(s\) with
\[
     v\le P\Big(1+\sum_l n_l\Big)+2T\,2^{\lceil s/2\rceil(R+b_K)}
\]
parameters. Its entries count subsets of at most \(k\) primes,
so we can use \(H=2^k\). By \(\binom{v+smH}{v}\le(1+smH)^v\), the
base-two logarithm of the number of possibilities per small part,
including the choices of divisions and changes, is at most
\[
                     \exp\big(((\theta'+c_0)/2+o(1))L_k\big).
\]
Indeed \(\log m=O(L_k)\), \(\sum n_l\le k^{O(1)}\), and
\(\lceil s/2\rceil(R+b_K)\log 2=(c_0/2+o(1))L_k\).
Since \((\theta'+c_0)/2<c_0\), multiplying by the polynomial number
of small parts and by the fibre bound as before gives \(o(N)\) bits,
a contradiction. This proves the assertion for a full table. In
particular its complex border rank exceeds \(P\) even after \(P\)
changes.

\paragraph{Fixing two subset sizes.}
Split the blocks of this table into \(U,V\). Suppose that every
pair of totals admits the proposed approximation at \(\theta\).
We want to extend each approximating sum by zero outside its pair.
When a term uses a different division, neither factor need know
the total on \(U\). We therefore express the restriction itself
as a short sum of product terms.

Put \(q=k+1\) and let \(\zeta\) be a primitive \(q\)th root of unity.
Since both totals lie in \([0,k]\), summing two geometric series gives
\[
 \ind_{\{w_U=r_1,\,w_V=r_2\}}=
 \frac1{q^2}\sum_{u,v=0}^{q-1}\zeta^{-ur_1-vr_2}
      \prod_{i\in U}\zeta^{u|I_i|}\prod_{i\in V}\zeta^{v|I_i|}.
\]
Extend each factor arbitrarily to all inputs of its own variables.
Multiply each approximating sum by this indicator. Each phase is
absorbed by the factor containing its block, so every term keeps
its type and division at a cost of at most \(q^2\) copies. The new
sum vanishes identically outside its pair, even if its individual
terms diverge there.

Adding over at most \(q^2\) pairs gives an approximation to the full
table with at most \(q^2 B_\theta(k)\) changes, \(q^4 B_\theta(k)\)
product terms and \(q^4 B_{\theta/2}(k)\) balanced terms.
All three counts fit the larger budgets since \(\log q=o(L_k)\).
This contradicts the full-table conclusion. At fixed \(k\) there
are only finitely many choices of \(a,h\), partition, halves and
totals. One choice works for arbitrarily large cutoffs and hence
for every cutoff.
\end{proof}

For Theorem~\ref{matrix}, take \(D_1,D_2\) to be the products of
the primes in \(U,V\), respectively. A matrix of rank at most
\(B_{\theta/2}(k)\) is a sum of that many balanced terms with
\(C=U\). Proposition~\ref{ranksprop} rules this out after the
allowed changes.

The room to vary the primes in Theorem~\ref{patterns} is substantial.
For example one can meet all its pattern requirements with \(a=1\)
by enumerating, for each \(k\ge2\), all binary words on the entire
family of \(\lfloor k/2\rfloor\)-element subsets of \([k]\), with all
positive integer cutoffs. This family eventually has at least
\(B_\theta(k)\) members for each fixed \(\theta\). At each step use
fresh primes above the cutoff and include precisely the requested
products. With \(M\) the sum of indices already selected,
take all new primes above \(2M\). Unique factorization preserves the
earlier decisions. The partial sum has denominator at most \(b^M\)
and the positive remaining sum is \(O(b^{-2M})\), impossible for a
rational limit as \(M\to\infty\). Thus the membership test alone
cannot characterize rationality.

\section{Making a signed contribution survive}\label{survive}

We turn to Theorem~\ref{signed}. For a sum of nonnegative coefficients
we used the fact that additional divisors can only increase a count.
For a signed sum even a hundred nonzero terms can cancel.
We shall vary several groups of primes so that the mixed difference of
the counts is large and independent of the additional factors from
the sieve.

\subsection{Two scales with the same maximum}

Suppose the conclusion fails along a sequence with excluded lists
\(\calB\). Choose
\[
 \lambda=\tfrac12(\log2)\gamma^2<\beta_0<\beta_1<\beta_2<\beta_3<\beta
\]
and put
\[
 t=\lceil\exp(K^{\beta_2})\rceil,\quad L=t^5,\quad
 Y_j=X^{1/(2L^{s-j})}\quad(0\le j\le s).
\]
Then \(\log Y_0/\log Z=U/(2L^s)\) grows faster than any fixed power
of \(t\). At level \(j\) consider nonempty sets \(V\) of primes
above \(Z\) outside \(\calB\) such that for some \(a\le R_*\)
\[
          a\prod_{p\in V}p\le Y_j,\qquad
                         f\Big(a\prod_{p\in V}p\Big)\ne0.
\]
All have size at most \(s\), since the indices have at most
\(U/2+O_{R_*}(1)\) prime factors with multiplicity, and
\(R_*< X^{1/U^2}\).

Let \(M_j=t^{3(s+1-j)}\). Take \(r_j\) largest such that \(M_j\)
pairwise disjoint sets of size \(r_j\) exist at level \(j\).
These maxima exist. Apply Lemma~\ref{witness} at \(M=\sqrt{Y_0}\),
where \(M^{\eta/3}>Z,\ 3M\le Y_0\) and \(M^{\eta/4}>t_0 M_0\)
eventually, then pigeonhole by size. The \(s+1\) numbers \(r_j\)
are nondecreasing in \([1,s]\). Take \(r_j=r_{j+1}=r\) and
write \(Y=Y_{j+1}\).

For each larger size at level \(j+1\), take a maximal disjoint
collection. Its primes meet every set of that size. Add all these
primes to the excluded list, obtaining \(\calB'\) with at most
\(Z+s^2 M_{j+1}\le2Z\) members. At least \(M_j-s^2 M_{j+1}\)
of the disjoint \(r\)-sets at level \(j\) survive. Take \(t\)
having the same least multiplier \(a\) with a nonzero coefficient,
possible since \(M_j=t^3 M_{j+1}\). For an \(r\)-set write
\[
                  A(V)=\sum_{d\mid a} f\Big(d\prod_{p\in V}p\Big).
\]
On the chosen sets \(A(V)\ne0\) by minimality. Moreover any set
of more than \(r\) available primes has zero coefficient at every
multiplier through \(R_*\) for which the resulting index is at most
\(Y\). We will use both the smaller size bound \(Y^{1/L}\) on the
chosen products and this vanishing up to \(Y\).

\subsection{The array with a controlled modulus}\label{controlled}

Set \(\kappa=K+1,\ H=\lceil\exp(K^{\beta_3})\rceil\) and
\(N_0=\lceil\exp(K^{\beta_1})\rceil\).
Use Section~\ref{formal} with \(R=\lceil12\log_2 K\rceil\).
By \eqref{rows}, \(\log N_*\le K^{\beta_0}\) eventually, so
\(2^r N<N_0\). At each early input the number of outputs at stage
\(l\) is at most \(N_l/(K+1)^8\), by the final estimate of
Section~\ref{formal} and \(N_l^*/N_l=1+o(1)\).

We need \(a\) as the exact small part at \(\kappa\), and all
labels much smaller than \(Z\). We give the size details since the
prime progressions of Section~\ref{labels} would give no such bound.
Following \cite[Section~3]{hong}, take each prime \(p\le 2N_0H\)
to the least power exceeding \(10(R_*+2)(H+1)\) in \(W_0\). Modulo
this power put
\[
     n_0\equiv-\kappa+p^{v_p(a)}/e_p,\qquad
     e_p=\begin{cases}3&p=2,\\p+1&p\mid a,\ p>2,\\2&\text{otherwise}.\end{cases}
\]
Division here is by a unit. With \(u=j-\kappa\), the gcd of
\(n_0+j\) with \(W_0\) divides the nonzero integer
\[
          \left|(2u+1)(3u+1)\prod_{p\mid a}(p^{v_p(a)}+e_pu)\right|.
\]
Indeed at each prime its associated factor is congruent to
\(e_p(n_0+j)\), and \(e_p>1\) is coprime to \(p\). Through \(H\)
each associated factor has absolute value below the chosen prime
power, so the small part \(a_j\) is exact and \(a_\kappa=a\).
At all depths the gcd is at most \((2+K+j)^{O_{R_*}(1)}\).

Here is a bounded specialization of \eqref{label}. Put
\(\Lambda=\exp(\exp(K^{\beta_3}))\). At entry to a stage let
\(A_1\ge\Lambda\) bound the previous modulus and all evaluated
symbols, monomials, slopes and absolute shifts through \(H\).
Initially \(\log A_1\le\exp(3K^{\beta_3})\) suffices by the size
of \(W_0\). The sum of degrees of the polynomials to preserve in
Section~\ref{labels} is at most
\(O(s(HN_*)^4 2^{s+2})<\Lambda\), counting all paths, shift pairs
and string pairs. The formal sums of absolute coefficients of
\(U_i,V_i\) and \eqref{diff} are below \(\Lambda\) as well.
Indeed the early coefficient bounds in Section~\ref{formal} have
logarithms \(K^{o(1)}\), and \(h(j)=(2-j)h(1)+(j-1)h(2)\)
costs only a further factor \(3H\). Thus the corresponding evaluated
absolute values are at most \(\Lambda A_1^2\), since their monomials
are products of at most two old ones.

Choose \(\Delta_l\) among the first \(\lceil2\Lambda\rceil\) positive
multiples of \(W_{l-1}\) avoiding the forbidden steps, so
\(\Delta_l\le 3A_1^2\). Put \(B_0=A_1^{10}\), \(P=B_0^{10^8 N_l}\),
and use \(\alpha_l=1+\Delta_l C\) with integer \(P\le C\le2P\).
As in Hong's label sieve, exclude divisibility of
\(d_i=1+\Delta_l(C+U_i)\) by primes through \(P^{\delta/N_l}\).
A prime of \(\Delta_l\) needs no restriction. Every other one exceeds
\(2N_l\), so the at most \(N_l\) classes are admissible in
Section~\ref{sieves} at scale \(P\), since
\(\log N_l\le K^{\beta_0}\) and \(\log\log P\ge K^{\beta_3}\).
There are \(P^{1-o(1)}\) surviving choices, enough to avoid the
remaining forbidden roots for \(\alpha_l\).
The labels lie between 2 and \(P^2\), and their prime factors exceed
\(B_0^{500}\). This meets all the bounds in Section~\ref{labels},
gives pairwise coprimality by the differences \(U_i-U_{i'}\), and
gives \(\Omega(d_i)\le2N_l/\delta\).

Replace \(A_1\) for the next stage by
\(P^{20(N_l+1)(1+2^s)}\), sufficient by the degree bound, the
modulus product and the affine recursion. Each update multiplies
\(\log A_1\) by at most \(\exp(O(K^{\beta_1}))\). Since
\(sK^{\beta_1}=o(K^{\beta_3})\), the final modulus \(W=W_s\),
slopes, absolute shifts through \(H\) and differences are all
\[
           \le\exp(\exp(4K^{\beta_3}))=X^{o(1/U^2)}
\]
by \(\log X\ge e^K\). In particular they are below \(Z\).

\subsection{A large mixed difference}

Order each chosen \(r\)-set and put its \(i\)th prime in group \(i\).
The array \(A(p_1,\ldots,p_r)\) has \(t\) nonzero diagonal entries.
Give every prime an independent fair sign. The expected square of
the sum of \(A\) times the products of the signs is the sum of the
squares of the entries by orthogonality, at least \(t\). Splitting a
successful choice into its \(2^r\) sign rectangles gives subsets
\(S_i\) of the groups such that
\begin{equation}\label{rectangle}
  \left|\sum_{p_i\in S_i,\ 1\le i\le r} A(p_1,\ldots,p_r)\right|
                                      \ge 2^{-r}\sqrt t .
\end{equation}

We would like to switch each group between the empty set and \(S_i\).
The alternating difference then removes terms that miss a group.
For example with two groups the four counts enter with signs
\(+,-,-,+\), so a term using only the first group cancels separately
at each setting of that group. The difficulty is that the whole
product must also stay fixed modulo \(W\). Adding a compensating factor
can spoil the alternating difference. We use two factors with the same
individual distributions at either setting.

For each group prepare two separate lists, each with one squarefree
representative of every unit modulo \(W\), in \([Z^C,2Z^C]\) for
\(C=10^7\). Use disjoint prime supports above \(Z^3\) avoiding
\(\calB'\) and the original groups. To see existence, at scale
\(P=Z^C\) use the prescribed progression with slope \(W=Z^{o(1)}\).
Section~\ref{sieves} with one row allows us to exclude divisibility by
all primes through \(Z^3<P^\delta\) outside \(W\). The progression
already avoids primes of \(W\). There are \(O(Z)\) forbidden primes
including earlier choices, since there are \(2r\varphi(W)=Z^{o(1)}\)
representatives, each with at most \(C\) factors. By \eqref{res}
the remaining forbidden primes and squares of primes above \(Z^3\)
together cost
\(O(Z(Z^{-3}+P^{-3/4})+Z^{-3}+P^{-1/4})=o(1)\).
This proves existence successively.

For an alternative with original product of residue \(b_0\), use
representatives in its group's two lists of residues \(u,b_0^{-1}u^{-1}\),
where \(u\) is a uniform unit, independently across groups and settings.
Each corrected product has residue one modulo \(W\).
Write \(T_{i,0},T_{i,1}\) for the sets of prime factors after correcting
\(\varnothing,S_i\), respectively. Each of the two residues is uniform
at either setting, even though the residues in one setting are dependent.
Thus each list contributes the same expected prime indicator at both
settings. Independence across groups now gives
\[
  \E\prod_{i=1}^r
    \big(\ind_{\{p_i\in T_{i,1}\}}-\ind_{\{p_i\in T_{i,0}\}}\big)
     =\prod_{i=1}^r\ind_{\{p_i\in S_i\}} .
\]
Multiply by \(A(p_1,\ldots,p_r)\) and sum over the possible primes in
each group. The expected mixed difference of the corrected sums equals
the original sum in \eqref{rectangle}. Fix a realization whose absolute
difference is at least \(2^{-r}\sqrt t\).

For \(\xi\in\{0,1\}^r\) let \(B_\xi\) be the product at that setting
and \(\sigma_\xi=(-1)^{r-|\xi|}\). Let \(\mathcal P\) be all primes
in the fixed alternatives. A representative reused at both settings
of its own group creates no repeated factor in a single product. We have
\begin{equation}\label{sizepool}
  B_\xi\equiv1\bmod W,\quad |\mathcal P|=O(rt),\qquad
  \prod_{p\in\mathcal P}p\le Y^{t/L}(2Z^C)^{4r}<Y^{0.0001}.
\end{equation}
Here the original disjoint products were bounded by \(Y^{1/L}\).
For any common squarefree \(v\) on primes above \(Z\) avoiding
\(\calB'\cup\mathcal P\) with every \(a B_\xi v\le Y\), we obtain
\begin{equation}\label{mixed}
                \left|\sum_\xi \sigma_\xi F(a B_\xi v)\right|
                                      \ge 2^{-r}\sqrt t.
\end{equation}
A divisor missing a group cancels. By the maximality argument at
level \(j+1\), any remaining nonzero term must use exactly one prime
per group and none from \(v\). Summing over the divisors of \(a\)
gives exactly the corrected rectangular sums.

\section{One common cofactor and the determinant}

\subsection{Sampling a column}

Use one column for each designated path \(i\). Write
\(m_{\nu,\xi}^{(i)}\) for the cut on path \(\nu\) in trial \(\xi\)
of this column. For the \(2^r\) trials set
\begin{equation}\label{trial}
 n_\xi^{(i)}=D_i a B_\xi v_i-h_i(\kappa),\qquad
                      Y^{0.99}<v_i\le2Y^{0.99}.
\end{equation}
The same cofactor \(v_i\) must work for every path and trial in
column \(i\). We suppress \(i\) while considering one column.
We can put \(v\)
in one unit class modulo \(W\) so that all \(n_\xi\) meet the array
congruences. Indeed for any terminal representative \(n_*\) of
the array class, \((n_*+h_i(\kappa))/(D_i a)\) is an integer coprime
to \(W\) by exact occurrence of the labels and the small part.
Take this class for \(v\) and use \eqref{sizepool}. Thus the
designated reading is \(m_{i,\xi}+\kappa=aB_\xi v\).

For each \(p\in\mathcal P\) choose also a unit class of \(v\bmod p\).
In a trial with \(p\mid B_\xi\), it occurs only at the designated
position through \(H\), since the shift differences are nonzero
and smaller than \(p\). There it occurs exactly once. In any other
trial each possible unwanted occurrence excludes one class.
We can avoid them all since \(1+2^r NH<p\).
Put \(W'=W\prod_{p\in\mathcal P}p\) and write \(v=v_*+W'u\).
The interval for \(u\) has length at least \(Y^{0.98}\) by
\eqref{sizepool} and \(W=Y^{o(1)}\).

Use the sieve of Section~\ref{sieves} with \(P=Y\) and
\(N'=2^r N\) rows, one for each path and trial. Each form
\(y=n_\xi+h_\nu(l)\) has slope \(D_i a B_\xi W'\) in \(u\),
with exactly the prime support of \(W'\).
The values are positive and below \(Y\) through \(\sqrt Y\) by
\eqref{trial}, the affine shifts with slopes \(Y^{o(1)}\) and
\eqref{sizepool}. The starts are positive as well. We have
\[
 \log\log Y\ge\log\log X-O(s\log t)\ge K-o(K),
        \qquad J=\lceil100\log\log Y\rceil\ge90K,
        \qquad N'\le(\log Y)^{1/10}.
\]
For \(g=(y,D_i a B_\xi W')\), exact valuations through \(H\)
give \((y/g,W')=1\). At depths through \(\kappa\) the quotient has
all primes above \(z_\kappa=Y^{\delta/(N'\kappa^4)}\), since \(W_0\)
contains the primes through \(2N'\kappa\). In particular
\[
            \frac{\log z_\kappa}{\log Z}
                 \ge\frac{\delta U}{2L^s N'\kappa^4}\longrightarrow\infty .
\]
With probability \(1-o(1)\) all these quotients are squarefree and
avoid \(\calB'\). By \eqref{res} the union cost is at most
\[
     O\big(N'\kappa(z_\kappa^{-1}+Y^{-1/4}
                  + Z(z_\kappa^{-1}+Y^{-3/4}))\big)=o(1).
\]
At the designated positions the quotient is \(v\) itself. Thus
\eqref{mixed} holds, including its size condition by \eqref{trial}.

Through \(\kappa\) each such terminal value has at most
\[
  O_{R_*}(\log(2K))+2sN^2/\delta+O(rt)+2N'\kappa^4/\delta < U
\]
prime factors counted with multiplicity. These terms cover the small
part, all labels, the inserted primes and the remaining quotient.
Its part supported on \(W\) divides \(W\), hence is below \(X^{1/U^2}\).
The other part is squarefree on primes above \(Z\) outside the original
list \(\calB\). Since \(y<Y\le X\), the assumed failure of
Theorem~\ref{signed} implies that every divisor carrying a nonzero
coefficient and involving a prime above \(Z\) has at most \(s\)
distinct prime factors.

\subsection{Bounding the rest of the column}

At any designated position the last restriction gives
\begin{equation}\label{small}
 |F(aB_\xi v)|\le \sup|f|\,\big(\tau(a)+(1+U)^s\big)=\exp(o(K)).
\end{equation}
Indeed a divisor with at most \(s\) distinct primes can be recorded
using one slot per prime and its chosen exponent, with at most \(U\)
possible prime-exponent pairs, and zero padding. Also
\(s\log(1+U)=o(K)\).

Sum the absolute counts \(|F(m_{\nu,\xi}+l)|\) with weights
\(b^{\kappa-l}\) over all trials and paths for \(l\ge\kappa\),
omitting just the designated positions at \(\kappa\).
We claim the expected total, before requiring the good event, is
\(o(t^{1/4})\).

Through \(\min(H,J)\) the path labels cancel in \eqref{read} and no
inserted primes occur at the positions being estimated. The remaining
fixed part is \(a_l\le(2+K+l)^{O_{R_*}(1)}\). The coprime estimate
in \eqref{mean} gives a total
\(O_f((N')^5(K+1)^{O_{R_*}(1)})=o(t^{1/4})\), since
\(\log N'\le K^{\beta_0}+O(s)\).

For \(l>H\) exact valuations are no longer needed. The slope divides
\(W^3(\prod_{p\in\mathcal P}p)^2\), using \(a\mid W,\ D_i\mid W\).
The gcd with \(W_0\) has the polynomial bound of
Section~\ref{controlled} at every depth, since the shifts equal \(l\)
modulo \(W_0\). Cubing a modulus increases each capped valuation by
at most a factor three. The squared label moduli and inserted primes
therefore give
\[
          \log\tau(g)\ll_{R_*}\log(2+K+l)+sN^2+rt=o(l)
                          \qquad(l>H)
\]
uniformly, since \(\beta_3>\beta_2>\beta_0\). Thus the weighted sum
for \(H<l\le J\) tends to zero by \eqref{mean} with the extra
\(\tau(g)^2\) factor and \(\tau(y)\le\tau(g)\tau(y/g)\).

For \(J<l\le\sqrt Y\) use the unrestricted mean in \eqref{mean}.
Through \(H\) we still have just the polynomial small part after
removing path labels. Beyond \(H\) the gcd bound just proved applies.
In either case the cost is
\(O_f(N'(\log Y)^2 b^{\kappa-J/2})=o(1)\), since the remaining
factors are at most \(b^{l/2}\) for large \(K\),
\(2\log\log Y\le J/50\) and \(J\ge90K\).
Above \(\sqrt Y\) the bound \(O_f(Y+l)\) and geometric decay suffice.
This proves the claim whether \(H\) exceeds \(J\) or not.

\subsection{An integer determinant of impossible size}

Fix a good \(v_i\) separately in each column with total error at most
\(t^{1/4}\), possible by Markov's inequality. Form the matrix whose
column \(i\) is
\[
                  \left(\sum_\xi\sigma_\xi
                           C(m_{\nu,\xi}^{(i)}+K)\right)_\nu .
\]
Its entries are integers by \eqref{tail}. After extracting the common
factor \(Q/b\), the intended diagonal term has magnitude at least
\(2^{-r}\sqrt t>2t^{1/4}\) by \eqref{mixed}. Thus each column has
diagonal magnitude greater than the sum of the other magnitudes.
A left null vector is impossible by considering its largest coordinate.
Every column has norm at most \(b^{o(K)}\) by \eqref{small} and
\(2^r=b^{o(K)}\), so Hadamard's inequality gives
\(0<|\det|\le b^{o(KN)}\).

\newpage
We recall the divisibility argument of Hong
\cite[equation~(2)]{determinant}, in the iterated form of
\cite[Section~4]{hong}. At an early depth fix a path and denote its
successive labels by \(d_1,\ldots,d_s\). Let \(G_l(y)\) be the sum
of \(f(d)\) over \(d\mid y\) sharing a prime with each of the first
\(l\) labels. Thus \(G_0=F\). Since \(y_l=d_l y_{l-1}\) with coprime
factors, divisors avoiding \(d_l\) give
\(G_{l-1}(y_{l-1})=G_{l-1}(y_l)-G_l(y_l)\). Iteration gives
\[
 F(m_{\nu,\xi}^{(i)}+j)=
       \sum_{l=1}^s(-1)^{l-1}G_{l-1}(y_l)+(-1)^sG_s(y_s).
\]
The last term is fixed across trials and columns. Any contributing
divisor already uses \(s\) different label primes, so it cannot also
use a prime above \(Z\). All remaining factors are fixed by the
terminal congruences.

For the \(l\)th term fix every choice except at stage \(l\). The
prefix fixes the function \(G_{l-1}\), and the suffix determines
\(n_l\) from the terminal integer. Within this slice the values are
therefore constant on each class of equal output shifts at stage
\(l\). The partition is independent of the column and trial. There
are \(N/N_l\) slices with at most \(N_l/(K+1)^8\) outputs each.
After summing over early depths with fixed weights, all these vectors
belong to one rational space of dimension at most
\[
                     d_0=1+sKN/(K+1)^8=o(N),
\]
where one vector suffices for the combined fixed terms. Here
\(N_l\ge(K+1)^8\) since each stage has at least one output.
Finally
\[
       C(m+K)=b^K C(m)-Q\sum_{j=1}^K b^{K-j} F(m+j).
\]
Even after the signed combinations each column is \(b^K\) times
an integer column plus an integer column in this same space.
In the multilinear expansion more than \(\lfloor d_0\rfloor\)
columns from the space give zero. Hence \(b^{K(N-\lfloor d_0\rfloor)}\)
divides the determinant, contradicting its upper bound. This proves
Theorem~\ref{signed}.

\section*{Verification}
An independent AI audit on 27 December 2026 checked the proofs and
exposition of the 16-page draft and reproduced its finite calculations.
Corollary~\ref{layers} and the stronger mixed decomposition bound in
Proposition~\ref{ranksprop} were added after that review.

From the root of the extracted
\href{https://github.com/twinheterodox/lambert-series-and-recurrences/blob/main/lambert-sum-complexity/output/pdf/lambert-sum-complexity-checks.zip}{verification archive}
run \texttt{python3 -I checks/check.py}. From the root of the
extracted Hexagon source archive run \texttt{python3 -I anc/checks/check.py}.
The checks cover the signed
example, the reflection counts, the two rows with labels \(41,71\),
projection onto paths, restriction to two subset sizes, the mixed
difference with a common cofactor, the compensating residues and the
iterated divisor identity. The estimates with growing parameters are
proved in the text.


\newpage
\begin{thebibliography}{99}
\bibitem{cook} W.~Cook,
\href{https://wcook04.github.io/practical-formal-verification/papers/erdos257-mersenne-reasoning-surface.pdf}{Reciprocal Mersenne subseries. Support criteria, finite arithmetic and conditional orbit problems},
30 September 2026.
\bibitem{lambert} P.~Erd\H{o}s,
\href{https://www.renyi.hu/~p_erdos/1948-04.pdf}{On arithmetical properties of Lambert series},
\emph{J. Indian Math. Soc.} \textbf{12} (1948), 63--66.
\bibitem{erdos} P.~Erd\H{o}s,
\href{https://doi.org/10.1017/CBO9780511897184.009}{On the irrationality of certain series: problems and results},
in \emph{New Advances in Transcendence Theory}, Cambridge University Press,
1988, 102--109.
\bibitem{gt} B.~Green and T.~Tao,
\href{https://doi.org/10.4007/annals.2008.167.481}{The primes contain
arbitrarily long arithmetic progressions}, \emph{Ann. of Math.}
\textbf{167} (2008), 481--547.
\bibitem{determinant} C.~M.~Hong,
\href{https://doi.org/10.5281/zenodo.25462274}{Erd\H{o}s Problem 69:
A short, Lean-verified proof by exact cancellation in a determinant},
Zenodo 25462274, 2026.
\bibitem{hong} C.~M.~Hong,
\href{https://hexagonmath.org/2612.08114v1}{Erd\H{o}s Problem 257:
Growing prime-factor bounds with a small radix}, Hexagon 2612.08114v1, 2026.
\bibitem{kovactao} V.~Kova\v{c} and T.~Tao,
\href{https://arxiv.org/abs/2406.17593v4}{On several irrationality problems
for Ahmes series}, arXiv:2406.17593v4, 2025.
\bibitem{mertens} F.~Mertens,
\href{https://doi.org/10.1515/crll.1874.78.46}{Ein Beitrag zur analytischen
Zahlentheorie}, \emph{J. reine angew. Math.} \textbf{78} (1874), 46--62.
\bibitem{ringer} S.~Ringer,
\href{https://hexagonmath.org/2612.01141v1}{The Erd\H{o}s--Borwein
constant and the digits of Lambert series}, Hexagon 2612.01141v1, 2026.
\bibitem{sauer} N.~Sauer,
\href{https://doi.org/10.1016/0097-3165(72)90019-2}{On the density of
families of sets}, \emph{J. Combin. Theory Ser. A} \textbf{13} (1972), 145--147.
\bibitem{shelah} S.~Shelah,
\href{https://doi.org/10.2140/pjm.1972.41.247}{A combinatorial problem:
stability and order for models and theories in infinitary languages},
\emph{Pacific J. Math.} \textbf{41} (1972), 247--261.
\bibitem{tt} T.~Tao and J.~Ter\"av\"ainen,
\href{https://arxiv.org/abs/2512.01739v2}{Quantitative correlations and
some problems on prime factors of consecutive integers},
arXiv:2512.01739v2, 2026.
\bibitem{ordered} twinheterodox,
\href{https://hexagonmath.org/2612.01396v1}{Linear independence of
Lambert sums for ordered sequences of prime colors},
Hexagon 2612.01396v1, 2026.
\bibitem{variation} twinheterodox,
\href{https://hexagonmath.org/2612.03007v1}{Variation of the coefficients
of a rational Lambert sum}, Hexagon 2612.03007v1, 2026.
\bibitem{mass} twinheterodox,
\href{https://hexagonmath.org/2612.02914v1}{Reciprocal mass of rational
Lambert sums}, Hexagon 2612.02914v1, 2026.
\bibitem{three} twinheterodox,
\href{https://hexagonmath.org/2612.01341v1}{Every infinite Lambert
subseries with at most three prime factors per exponent is irrational},
Hexagon 2612.01341v1, 2026.
\bibitem{williams} K.~S.~Williams,
\href{https://doi.org/10.1016/0022-314X(74)90032-8}{Mertens' theorem
for arithmetic progressions}, \emph{J. Number Theory} \textbf{6} (1974),
353--359.
\end{thebibliography}
\end{document}